\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=0.92in,vmargin=0.78in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={An Arithmetic Error at the Birth of the Modern Computer --- Binary Division and Rounding in the Burks--Goldstine--von Neumann Report},pdfsubject={Binary Division and Rounding in the Burks--Goldstine--von Neumann Report},pdfauthor={C. M. Hong},pdfstartview=FitH,pdfkeywords={John von Neumann, IAS computer, fixed-point arithmetic, rounding bias, binary division, Lean 4}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\code}[1]{\texttt{#1}}
\title[An arithmetic error at the birth of the modern computer]{An Arithmetic Error at the Birth of the Modern Computer}
\newcommand{\papersubtitle}{Binary Division and Rounding in the Burks--Goldstine--von Neumann Report}
\makeatletter
\renewcommand{\@settitle}{%
  \begin{center}
    {\Large\bfseries\@title\par}
    \vspace{4pt}
    {\normalsize\itshape\papersubtitle\par}
  \end{center}%
}
\makeatother
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026\quad\textnormal{DOI}\enspace\href{https://doi.org/10.5281/zenodo.25748657}{10.5281/zenodo.25748657}}

\begin{document}
\begin{abstract}
In their 1947 report on the IAS computer, Arthur W. Burks, Herman H. Goldstine and John von Neumann claimed that every partial remainder in division is strictly smaller in magnitude than the divisor. We disprove this claim. Dividing $1/4$ by $1/2$ gives successive remainders $0$ and $-1/2$. With $n\ge2$ fractional bits, exactly $(n-2)2^{n-1}+1$ pairs of positive words with dividend below divisor attain equality at the last step. Correcting the bound leaves the quotient unchanged. We prove that the restoring rule described in 1954 gives the same quotient code for $0<|x|<|y|$. Its strict bound also fails for a negative dividend. We also test the report's statistical estimate for multiplication. For $M=2^n$, rounding with ties upward gives mean signed error $n/(4M^2)$ for independent uniform nonnegative words and $(2^{\lceil n/2\rceil}-3)/(2M^2)$ when squaring one such word. Ties to even eliminate the first bias. No deterministic rule on the same grid eliminates the second. Lean~4 verifies the integer identities and bounds.
\end{abstract}
\maketitle

\section{Two claims about the last digit}

The 1946 design for the Institute for Advanced Study (IAS) computer put instructions and numbers in the same memory \cite[\S1.3]{first}. Its designers faced a less familiar choice about the last digit. The product accumulator could propagate a rounding increment. The quotient register could not. Burks, Goldstine and von Neumann therefore rounded products to nearest, with ties upward, and forced the last quotient bit to one \cite[\S5.12]{second}.

Even an exact binary quotient can change. In $(1/4)/(1/2)$ the first step gives the correct answer, but the next remainder reaches the endpoint excluded in the 1947 proof \cite[\S5.14]{second}. Put $M=2^n$ with $n\ge2$.

\begin{theorem}\label{division}
For $0<A<B<M$, let $r_j$ be the partial remainders of the 1947 report's division of $A/M$ by $B/M$, with zero treated as nonnegative. Then
\[
 -B/M\le r_j<B/M,\qquad
 r_{k+1}=-B/M\quad\Longleftrightarrow\quad B\mid 2^kA.
\]
At step $n$, exactly $(n-2)2^{n-1}+1$ such pairs attain the lower endpoint. For precisely these pairs the computed quotient exceeds $A/B$ by $1/M$.
\end{theorem}

For multiplication take $A$ uniformly distributed on $0,\ldots,M-1$ and put $X=A/M$. For an integer output code $f(A)$ write
\[
 b(f)=\E\big[f(A)/M-X^2\big]
     =M^{-3}\sum_{a=0}^{M-1}\big(Mf(a)-a^2\big).
\]
The product rule gives $u(a)=\lfloor(a^2+M/2)/M\rfloor$. Even at $a=M-1$ this rounds within the word.

\begin{theorem}\label{main}
The mean signed error of rounding a square by the product rule is
\begin{equation}\label{bias}
 b(u)=\frac{2^{\lceil n/2\rceil}-3}{2M^2}.
\end{equation}
\end{theorem}

Thus the bias has order $M^{-3/2}$. For every nonnegative integer $C$ it exceeds $C/M^2$ once $n\ge4C+6$, since $2^j\ge j+1$.

\section{From the EDVAC draft to the IAS report}

Von Neumann's \emph{First Draft of a Report on the EDVAC} dates from June 1945 \cite{edvac}. The present paper examines the subsequent joint IAS report. Its first edition appeared on 28 June 1946. In the second edition, dated 2 September 1947, the authors expanded the account of the arithmetic unit \cite[preface]{second}. The arithmetic error occurs in the division proof in that joint account. We cannot attribute it to an individual author.

The IAS project circulated its reports widely. Other teams drew on the design in building ILLIAC at the University of Illinois, JOHNNIAC at RAND and MANIAC at Los Alamos \cite{ias}. The reports let readers follow a calculation down to the level of a single bit. In a $40$-bit word, the machine could store two $20$-bit instructions or a number with one sign bit and $39$ fractional bits \cite[pp.~3--4, 22]{physical}. The designers had to decide what to do with the extra digits produced by arithmetic on those numbers.

\section{The missing endpoint in division}

The expanded division argument appears in the second edition \cite[\S5.14, eq.~(9), pp.~25--26]{second}. The authors use opposite signs to infer $|r_j|<|y|$ at every step, where $y$ is the divisor. Their calculation replaces the magnitude of a difference by the difference of the magnitudes. The correct expression is
\[
 |r_j|=\big|\,2|r_{j-1}|-|y|\,\big|.
\]
For $x=1/4$ and $y=1/2$ the first remainder is zero and the second is $-1/2$. Even taking the other sign at zero would give equality in magnitude. With the report's nonnegative sign bit for zero, the endpoint persists.

The authors recognized the possible quotient error. In \S5.15 they obtain $-25/64$ for the quotient of $15/64$ by $-5/8$, whose exact value is $-3/8$. They expressly note the error of one unit \cite[pp.~28--29]{second}. Theorem~\ref{division} counts the full-unit errors for positive operands. A half-open bound also occurs, in a different scaling, in Scholl et al.\ \cite[Lemma~2]{scholl}.

\begin{proof}[Proof of Theorem~\ref{division}]
Measure the remainders in word units, $R_j=Mr_j$. Start with $R_0=A$ and $Q_0=0$. Write $d_j=1$ when $R_j\ge0$ and $d_j=-1$ otherwise. The recurrences are
\begin{equation}\label{divstep}
 R_{j+1}=2R_j-d_j B,\qquad Q_{j+1}=2Q_j+d_j.
\end{equation}
Here $Q_j/2^j$ is the signed-digit approximation. Indeed if $\xi_{j+1}$ is the report's bit for subtracting $B$, then $d_j=2\xi_{j+1}-1$. Summing the negative units gives $-1+2^{-j}$, the sign adjustment and final bit of the reported quotient.

Each branch of \eqref{divstep} sends its half of $[-B,B)$ into $[-B,B)$. Induction gives
\[
 -B\le R_j<B,\qquad 2^jA=BQ_j+R_j.
\]
The next remainder is $-B$ precisely when $R_j=0$ or $-B$. These are the only multiples of $B$ in the interval, so the balance identity gives the divisibility test. At $j=n$ we obtain
\[
 -\frac1M<\frac{Q_n}{M}-\frac AB=-\frac{R_n}{MB}\le\frac1M.
\]
The upper equality is equivalent to $B\mid 2^{n-1}A$. Since $B<M$, the corrected bound still keeps the remainder within the machine's range.

For the count, temporarily include zero dividends. Let $T_k(b)$ count the $0\le a<b$ for which $b\mid 2^ka$, with $T_k(0)=0$. For an odd divisor only zero qualifies. For an even divisor, cancellation and periodicity give
\[
 T_{k+1}(2b)=2T_k(b).
\]
Let $F(m,k)=\sum_{b<2^{m+k}}T_k(b)$. Splitting by parity gives
\[
 F(m,0)=2^m-1,\qquad F(m,k+1)=2F(m,k)+2^{m+k}.
\]
Induction yields $2(F(m,k)+2^k)=(k+2)2^{m+k}$. Set $m=1$, $k=n-1$ and remove the $M-1$ zero dividends. The result is $(n-2)2^{n-1}+1$.
\end{proof}

At $39$ bits this gives $10\,170\,482\,556\,929$ pairs. The count is small relative to the full triangle of $(M-1)(M-2)/2$ pairs. It equals the familiar sequence A000337 at index $n-1$ \cite{oeis}. Its significance here is the interpretation as the exact number of endpoint cases.

\section{The quotient in the completed machine}

In 1954 Goldstine, Pomerene and Smith described the completed arithmetic unit \cite[pp.~17--20, 27--29]{physical}. A December report describes the check for improper quotients \cite[p.~I-48]{spill}. The machine retained the final one but changed how it computed the preceding bits. The 1947 proposal keeps a negative trial remainder and compensates at the next step. For positive operands the 1954 restoring rule discards a negative trial and keeps the doubled remainder.

The January report starts with half the dividend. For $0<A<B$ the sign step doubles it without subtracting the divisor \cite[pp.~17--18, eqs.~(1)--(3)]{physical}. In word units the restoring remainder is now $V_0=A$. Let $P_0=0$ and let $P_j$ encode the first $j$ fractional bits. The subsequent steps are
\[
 e_j=\begin{cases}1&2V_j\ge B,\\0&2V_j<B,\end{cases}
 \qquad V_{j+1}=2V_j-e_jB,\qquad P_{j+1}=2P_j+e_j .
\]
At $n$ fractional bits the output code is $2P_{n-1}+1$.

\begin{proposition}\label{equiv}
For every $j\ge0$ the two procedures satisfy
\[
 0\le V_j<B,\qquad R_{j+1}=2V_j-B,\qquad Q_{j+1}=2P_j+1.
\]
Thus their final quotient codes agree. The full-unit overestimate occurs precisely when $V_{n-1}=0$.
\end{proposition}
\begin{proof}
The two restoring branches preserve $0\le V_j<B$. The identities start with $R_1=2A-B$ and $Q_1=1$. If they hold at $j$, the sign test on $R_{j+1}$ gives $d_{j+1}=2e_j-1$. Substitution in \eqref{divstep} gives
\[
 R_{j+2}=2(2V_j-e_jB)-B,\qquad Q_{j+2}=2(2P_j+e_j)+1.
\]
This proves the identities. By Theorem~\ref{division} the upper error bound is attained exactly when $R_n=-B$, equivalently $V_{n-1}=0$.
\end{proof}

Consider the original counterexample, $(1/4)/(1/2)$. The restoring division produces the exact prefix $0.100\ldots0$ in binary. Appending the compulsory one changes the answer from $1/2$ to $1/2+2^{-39}$ at the IAS precision. Thus the corrected proof leaves the output unchanged. It explains precisely when the last bit moves an already exact answer by a full unit.

For positive inputs, Theorem~\ref{division} therefore counts the same full-unit errors in both procedures. The remainders at these errors differ. One procedure stores the negative of the divisor and the other stores zero.

\subsection*{Signed operands}
Write $x=A/M$ and $y=tB/M$, where $t=\pm1$, $0<|A|<B$ and both inputs lie in $[-1,1)$. We use the report's condition $|x/y|<1$ and its example with a negative divisor \cite[pp.~25, 28--29]{second}. In \eqref{divstep} let $R,Q$ refer to the signed dividend $A$ with \emph{positive} divisor magnitude $B$. Write $s=1$ for $A>0$ and $s=-1$ for $A<0$.

\begin{proposition}\label{signed}
With divisor $tB$, the 1947 rule gives remainder $R_j$ and quotient code $tQ_j$. In the 1954 rule put $V_0=A$, $P_0=0$ and let $P_j$ encode the first $j$ acceptance decisions before any complementation. Then
\[
 R_{j+1}=2V_j-sB,\qquad tQ_{j+1}=st(2P_j+1).
\]
For $A<0$ the restoring range is $-B\le V_j<0$. The two output codes agree for all four sign combinations.
\end{proposition}

\begin{proof}
The sign comparison in the 1947 rule changes $d_j$ to $td_j$. The subtracted product $(td_j)(tB)$ stays the same, so the quotient code acquires the factor $t$ and the remainders are unchanged.

In the 1954 rule the trial is $2V_j-sB$, since the sign of $xy$ is $st$. A trial is accepted when its sign agrees with that of $V_j$, with zero treated as nonnegative \cite[pp.~17--20]{physical}. Proposition~\ref{equiv} handles $s=1$. For $s=-1$ put $e_j=1$ if $2V_j+B<0$ and $e_j=0$ otherwise. Then
\[
 V_{j+1}=2V_j+e_jB,\qquad P_{j+1}=2P_j+e_j .
\]
Both branches preserve $[-B,0)$. Initially $R_1=2A+B$ and $Q_1=-1$. Given $R_{j+1}=2V_j+B$, the next digit is $1-2e_j$. Substitution gives $R_{j+2}=2V_{j+1}+B$ and $Q_{j+2}=-(2P_{j+1}+1)$.

Finally, for unlike signs the 1954 rule sets the sign bit and complements each of the $j$ prefix bits. Their signed code is $-2^j+(2^j-1-P_j)=-1-P_j$. Appending one gives $-(2P_j+1)$. For like signs it gives $2P_j+1$.
\end{proof}

There is a second endpoint to check. For $x=-1/4$ and $y=1/2$ the first trial after the sign step is zero. The negative dividend makes the rule reject that trial, leaving $-1/2$. On p.~19 the 1954 proof factors the sign of the dividend out of the trial sign \cite{physical}. This fails at zero because the sign bit assigns $+1$ to zero even when the dividend is negative. The example disproves the strict bound on p.~18 under that convention.

At the edge of the word range, the 1947 rule with $x=1/2$ and $y=-1$ gives $r_1=0$ and $r_2=-1$. Thus even the strict lower bound $r_j>-1$ used in the carry discussion \cite[p.~25]{second} can fail. The corrected interval still fits in a signed word, which includes $-1$. The comparison concerns the printed arithmetic rules. It makes no assumption about circuit timing.

\section{Independent factors and independent digits}

The report models unused digits as independent fair bits where that assumption is plausible \cite[\S5.12, pp.~20--22]{second}. At the rounding step a uniform low word would give a bias of $1/(2M^2)$, since opposite residues cancel except at the midpoint. The authors give the order $M^{-2}$ for multiplication in both editions \cite[p.~28]{first}, \cite[p.~22]{second}. They describe the statistical model as a heuristic. Theorem~\ref{main} shows why its scale cannot be transferred to squaring even when the bits of the input are independent and fair. For instance, a square can only end in $00$ or $01$ in binary.

The report also treats squaring explicitly on p.~21 of the second edition. There the question is how an earlier approximation to an operand affects its square. If $\E X=x$, then $\E X^2-x^2=\operatorname{Var}(X)$. Here each operand is exact and only the product is rounded. The two sources of bias can be separated even when they occur in the same calculation.

Urabe \cite{urabe}, Ecker \cite{ecker}, Goodman \cite{goodman} and Bareiss and Barlow \cite{bb} studied the distribution of multiplication errors. In particular, the first mean below follows from \cite[Theorem~2, (8) and (15)]{bb}. Their first factor excludes zero and their error has the opposite sign. In base two their midpoint probability is $n/(2(M-1))$. Including a zero first factor multiplies it by $(M-1)/M$. We give a direct proof to compare two tie rules on the same input space.

\begin{proposition}\label{independent}
For independent $A,B$ uniform on $\{0,\ldots,M-1\}$, round $AB/M^2$ to the nearest multiple of $1/M$. The mean of the rounded value minus the exact product is $n/(4M^2)$ with ties upward and zero with ties to even.
\end{proposition}

\begin{proof}
Fix $a>0$ and put $d=\gcd(a,M)$. As $b$ runs through the $M$ codes, $ab$ modulo $M$ takes each multiple of $d$ exactly $d$ times. Errors at nonzero residues $r$ and $M-r$ cancel except at $M/2$. This midpoint occurs $d$ times, each contributing $1/(2M)$ under upward rounding. The zero row contributes nothing. Exactly $M/2^{k+1}$ rows have $d=2^k$ for each $0\le k<n$. Thus the number of midpoint pairs is
\[
 \sum_{k=0}^{n-1}2^k M/2^{k+1}=nM/2 .
\]
Dividing by $M^2$ and multiplying by $1/(2M)$ gives the first mean.

At a tie write $ab=qM+M/2$. If $a$ is even, replacing $b$ by $M-b$ changes the lower code from $q$ to $a-q-1$, reversing parity. If $a$ is odd, $b$ must be even since $n\ge2$. Replacing $a$ by $M-a$ then gives lower code $b-q-1$, again reversing parity. These involutions preserve their respective classes and pair every upward decision with a downward one.
\end{proof}

The two input words are independent, yet their product lands at a midpoint $n/2$ times as often as a uniform low word would. The first edition's suggestion of ties to even \cite[p.~28]{first} removes this bias exactly. Reusing the same word for both factors changes the residue distribution again. Ahmadi and Zwolinski \cite{az} discuss that dependence for truncation. Petra et al.\ \cite{petra} study mean-square error when a squarer omits partial products. Here we retain the full product until the final rounding.

\section{The sum of the squaring errors}

Write $[z]_m$ for the least nonnegative residue of $z$ modulo $m$. Define
\[
 H(m)=\sum_{a<m}[a^2]_m,\qquad
 U(m)=\sum_{a<m}[(2a+1)^2]_{4m},
\]
where each sum starts at zero. The first sum is OEIS A048153 \cite{oeis}. For even $m$ put
\[
 S(m)=\sum_{a<m}\left(m\left\lfloor\frac{a^2+m/2}{m}\right\rfloor-a^2\right).
\]
The distinction between the period $m$ in $U(m)$ and its modulus $4m$ accounts for a factor of two below.

\begin{proof}[Proof of Theorem~\ref{main}]
For $h>0$, adding $h$ exchanges the two halves of the residues modulo $2h$. Hence
\begin{equation}\label{switch}
 [z]_{2h}+[z+h]_{2h}=2[z]_h+h.
\end{equation}
The signed rounding error in integer units is $h-[z+h]_{2h}=[z]_{2h}-2[z]_h$. As $a$ runs from $0$ to $2h-1$, $[a^2]_h$ repeats twice. Consequently
\begin{equation}\label{SH}
 S(2h)=H(2h)-4H(h).
\end{equation}
Split the squares modulo $4m$ by parity. The even terms are $4[a^2]_m$ and the odd terms are $[(2a+1)^2]_{4m}$. Both lists repeat after $m$ indices, so
\begin{equation}\label{HU}
 H(4m)=8H(m)+2U(m).
\end{equation}
For even $m$, the difference $(2(a+m)+1)^2-(2a+1)^2$ is congruent to $4m$ modulo $8m$. Pairing indices $a$ and $a+m$ in $U(2m)$ and applying \eqref{switch} gives
\[
 U(2m)=2U(m)+4m^2.
\]
Since $U(2)=2$, induction yields $U(m)=m(2m-3)$ for powers of two $m\ge2$.

For a power of two $M\ge4$, equations \eqref{SH} and \eqref{HU} now give
\begin{align}
 S(4M)&=8S(M)+2U(M)-8U(M/2)\notag\\
      &=8S(M)+6M.\label{step}
\end{align}
Thus $2S(4M)/(4M)+3=2(2S(M)/M+3)$. Starting from $S(4)=-2$ and $S(8)=4$, the two parity classes give $2S(M)/M+3=2^{\lceil n/2\rceil}$. Division by the scale and the number of inputs gives \eqref{bias}.
\end{proof}

For signed inputs omit $-1$, whose square $+1$ overflows. On the remaining $2M-1$ words, each positive magnitude occurs twice and zero contributes no error. The mean for a uniform signed square is therefore $2M b(u)/(2M-1)$, still of order $M^{-3/2}$.

\noindent\textit{Remark on a residue recurrence.}
The odd residue sum $2U(m)$ for $4m=2^j$ occurs in OEIS A187468 \cite{oeis}. In 2013 R.~J. Mathar recorded an apparent recurrence there for the even contribution $8H(2^{j-2})$. To see it, put $H_i=H(2^i)$. Subtract twice \eqref{step} at $M=2^{i-3}$ from \eqref{step} at $M=2^{i-2}$ and use \eqref{SH}. This proves
\[
 H_i=6H_{i-1}-48H_{i-3}+64H_{i-4}\qquad(i\ge5),
\]
which gives the stated recurrence for the even contribution from $j=7$ onward.

\section{Can a tie rule remove the bias?}

Let $g$ be the nearest code for a square with ties to even. The second edition omits the first edition’s example of this tie rule \cite[p.~22]{second}.

\begin{proposition}\label{ties}
If $n$ is even, no square is a midpoint and $g=u$. If $n=2k+1$ is odd, there are exactly $2^k$ midpoints, all with even lower code, and
\[
 b(g)=-\frac{3}{2M^2}.
\]
For every deterministic integer code $f$, $2M^2 b(f)$ is an odd integer. In particular $|b(f)|\ge 1/(2M^2)$. For odd $n$, rounding as in $g$ except for rounding up at $a=2^k$ gives a nearest code attaining the bound.
\end{proposition}

\begin{proof}
Write $M=2h$. A tie means $[a^2]_{2h}=h$, and a tie with even lower code means $[a^2]_{4h}=h$. Count the two conditions separately over $0\le a<2h$. When $h$ is replaced by $4h$, an odd input cannot satisfy either condition. Substituting $a=2i$ and cancelling four reduces each test to the old one on $0\le i<4h$. Each test has period $2h$, so both counts double. For $h=1$ both counts equal one, and for $h=2$ both are zero. This proves the tie assertions. When $n=2k+1$, changing all ties from up to even lowers the mean by $2^k/M^2$. Equation~\eqref{bias} gives the stated value.

Changing the output by one grid unit at any one word changes the mean by $1/M^2$. More generally,
\[
 2M^2b(f)=2^{\lceil n/2\rceil}-3+2\sum_{a<M}(f(a)-u(a)).
\]
The right side is odd. Finally $(2^k)^2=M/2$ at odd precision, so this particular input is a tie between codes zero and one. Choosing one raises $b(g)$ to $-1/(2M^2)$.
\end{proof}

For $n=3$ the ties occur at $a=2$ and $a=6$. In units of $1/(2M^2)$ the biases are $(+1,-3,-1)$ for rounding both up, rounding both down and rounding only the first up, respectively. The minimum concerns the absolute value of the mean signed error on the specified uniform grid. Randomization and changes of the input distribution fall outside this result.

\section{Practical size of the corrections}

The 1954 machine offered multiplication with and without rounding. With the accumulator initially clear, the rounded instruction adds $2^{-40}$ and retains $39$ fractional bits \cite[pp.~20, 27--29]{physical}. The predicted bias depends on the model.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Model & Mean signed error in units of $2^{-78}$\\
\midrule
Uniform discarded word & $0.5$\\
Independent uniform nonnegative factors & $9.75$\\
Square of a uniform nonnegative word & $524\,286.5$\\
\bottomrule
\end{tabular}
\end{center}
The last mean equals $1\,048\,573/2^{40}$ of one unit in the last place, less than one millionth of that unit. The same calculation at $8$ and $16$ fractional bits gives $13/512$ and $253/131\,072$ of a unit, respectively. These are single-operation means. Assessing a program requires its operand distribution and the propagation of errors through subsequent operations.

The division correction changes which remainders a proof must allow. It leaves the instructions and quotients intact. Neither calculation affects the stored-program principle.

\section{Formal verification}

These declarations are in namespace \code{IAS}. The integer sums represent $M^3 b(f)$ for squares and $M^4$ times the mean for independent products. In \code{sharp}, $BQ_n-MA$ is $MB$ times the signed quotient error.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declarations\\
\midrule
Independent products & \code{midpoint\_count}, \code{half\_midpoints}, \code{product\_bias}\\
Signed squares and examples & \code{signed\_square}, \code{bit\_examples}\\
Theorem~\ref{main} & \code{square\_bias}, \code{beyond}, \code{square39}\\
Residue recurrence & \code{mathar}\\
Proposition~\ref{ties} & \code{gauss\_even}, \code{gauss\_odd}, \code{grid\_obstruction}\\
Optimal rule & \code{lower}, \code{optimal\_odd}, \code{nearest\_best}\\
Theorem~\ref{division} & \code{bounds}, \code{endpoint}, \code{sharp}\\
Endpoint count & \code{count0}, \code{events\_count}, \code{count39}\\
Proposition~\ref{equiv} & \code{restoring\_bounds}, \code{same\_output}\\
Full-unit error & \code{zero\_rest}, \code{restoring\_error}\\
Signed division & \code{neg\_bounds}, \code{neg\_output}, \code{divisor\_sign}\\
Signed output & \code{trial\_signs}, \code{force\_one}, \code{signed\_output}, \code{signed\_examples}\\
\bottomrule
\end{tabular}
\end{center}

\noindent Lean counts product ties by splitting rows by parity. Reflection pairs decisions within even rows. In each odd row the sole tie occurs at $b=M/2$, with the lower code alternating in parity across those rows.

Lean~4.28.0 with Mathlib verifies the numbered results after clearing denominators, the residue recurrence and numerical examples. The proofs use no native evaluation or extra axioms. The companion ZIP at \href{https://doi.org/10.5281/zenodo.25748657}{doi:10.5281/zenodo.25748657} contains the source, axiom report and independent checks. Enumeration starts at $2$ bits and runs through $20$ for squares, $11$ for products, $10$ for positive division and $8$ for signed division. Interpretation of the historical sources lies outside the formalization.

\smallskip\noindent\begin{minipage}{\linewidth}{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}\end{minipage}

\end{document}